\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{calc,lmodern,amssymb,amsmath,amsthm}
\usepackage{xcolor}
\definecolor{ink}{RGB}{28,62,107}
\usepackage[colorlinks,linkcolor=ink,citecolor=ink,urlcolor=ink,bookmarksnumbered]{hyperref}
\hypersetup{pdfauthor={Luca Blanchi},pdftitle={Graded Algebras and Invisible Classes in the Bounded Cohomology of Free Groups}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\begin{document}
\title[Graded algebras in bounded cohomology]{Graded Algebras and Invisible Classes in the Bounded Cohomology of Free Groups}
\author{Luca Blanchi}
\date{January 3, 2027}
\thanks{Under my direction, AI systems developed the proofs and wrote and reviewed this paper. No human has reviewed the mathematics.}
\begin{abstract}
Every countable-dimensional connected graded-commutative real algebra
with zero degree-one part embeds in the bounded cohomology of the
free group of rank two. The embedding remains injective after reduction.
We also study reduced classes that vanish on every $\ell^1$-cycle.
In each degree at least three these invisible classes contain a copy
of $\ell^\infty/c_0$ complemented in reduced bounded cohomology, even
modulo the closed span of products of positive-degree classes.
Consequently reduced bounded cohomology in these degrees is not
isomorphic to a dual Banach space. In every even degree at least four
the invisible classes with all powers nonzero form a dense
$G_\delta$ in the invisible subspace for the norm topology.
The results hold for every acylindrically hyperbolic group. The common
ingredient is a multiplicative section of restriction to a free
subgroup of countably infinite rank.
\end{abstract}
\maketitle

\section{Introduction}

How much of a graded algebra can be prescribed inside the bounded cohomology of a fixed group? For instance, to exhibit two independent classes $x,y$ of degree two with $x^2+y^2=0$ and $xy\ne0$, one needs both a bounded primitive for the sum of squares and a way to detect the mixed product. We give a construction that does both for a countable system of real relations.

All groups are discrete and coefficients are trivial and real.
Throughout, $G$ denotes an acylindrically hyperbolic group and
$F_\infty$ the free group of countably infinite rank. We write $H_b^n$ for bounded cohomology with its quotient seminorm and $\overline H_b^n$ for the quotient by the classes of seminorm zero. Algebras are associative, unital and nonnegatively graded. Countable dimension refers to a finite or countably infinite Hamel basis.

\begin{theorem}\label{realisation}
Let $A$ be a countable-dimensional graded-commutative real algebra with $A^0=\mathbb R$ and $A^1=0$. There is a unital graded homomorphism
\[
 A\longrightarrow H_b^*(G)
\]
whose composite with reduction is injective. Its positive-degree image maps to zero in ordinary cohomology.
\end{theorem}

For the example above take the quotient of $\mathbb R[x,y]$ by $(x^2+y^2)$. The theorem also allows arbitrary real structure constants and relations in unbounded degrees. We need no norm on $A$.

Monod and Zhou \cite[Theorem 3.1 and Remark 4.2]{MZ} constructed a multiplicative left inverse to inflation along an epimorphism. Thus the bounded cohomology of every two-generated group is already an algebra retract of $H_b^*(F_2)$. For each finite $k$ they also found $k$ classes of degree two on
$F_2$ whose $r$th powers are linearly independent for every $r\ge1$ \cite[Theorems C and 4.1]{MZ}. Theorem~\ref{realisation} prescribes the relations among mixed
products as well, and detects every nonzero element after reduction.
Our passage from countably many generators to two uses a section in the opposite direction, from a subgroup to its ambient group. The linear extension in \cite[Lemma 21.1]{UG} does not give the requisite product identity.

\begin{theorem}\label{retract}
There is a fixed embedding $i:F_\infty\to G$ for which restriction has a unital multiplicative section. For every countable group $P$ there are unital graded maps
\[
 H_b^*(P)\xrightarrow{J_P}H_b^*(G)\xrightarrow{R_P}H_b^*(P),
 \qquad R_PJ_P=1.
\]
Both statements hold also after reduction. The return maps are contractive. The sections take positive degrees into the kernel of comparison with ordinary cohomology. Their norms in degree $n$ are at most
\[
\begin{array}{c|cc}
 &n=2&n\ge3\\ \hline
 F_2&6&(n+1)(n+2)\\
 G&24&2n(n+1)(n+2).
\end{array}
\]
\end{theorem}

The section is a sum of pullbacks. Diagonal terms in a product give the desired answer. The other terms admit primitives obtained by inserting one vertex. The difficulty is to keep the sum bounded \emph{after} this insertion. We choose a sparse set of conjugates in $F_2$ using uniqueness of three-term sums. In the ambient group we use the projection estimates of Frigerio, Pozzetti and Sisto \cite{FPS}.

For Theorem~\ref{realisation} we first truncate in degree. We construct a simplicial model in which each relation has a bounded primitive and each basis element has a dual $\ell^1$-cycle. The use of real coefficients matters here. In the additive group of the reals the ordinary bar complex sees additive maps that need not be real-linear. We control the coordinates of the simplices and the masses of infinite chains simultaneously. Rounding to lattices and filling the error eliminates these extra degrees of freedom. Strict hyperbolization then supplies a family of groups. A product identity for straightened chains and a weighted sum over a free product retain all the relations at once.

Our second application of Theorem~\ref{retract} concerns a different means of detecting classes. Let $I^n(G)$ be the kernel of evaluation of $\overline H_b^n(G)$ on all cycles of the completed $\ell^1$ bar complex. We call such reduced classes \emph{invisible}. Equivalently, $I^n(G)$
is the kernel of the canonical map to the dual of reduced
$\ell^1$-homology \cite[Remark 4.1]{LoehDual}. A class of seminorm zero has already disappeared in the reduction. This distinguishes the question from non-Hausdorffness as studied, for instance, in \cite{FFPS,UG}.

\begin{theorem}\label{dual}
For $n\ge3$, $I^n(G)$ contains a copy of $\ell^\infty/c_0$ complemented in $\overline H_b^n(G)$. Its image remains complemented and isomorphic to $\ell^\infty/c_0$ on taking the quotient by the closed span of products of two positive-degree classes. Neither the reduced cohomology, nor $I^n(G)$, nor this quotient is isomorphic to a complemented subspace of a dual Banach space.
\end{theorem}

Invisible classes can have nonzero products of arbitrarily high
order. In every even degree $d\ge4$, a dense $G_\delta$ in $I^d(G)$
consists of classes with all powers nonzero
(Corollary~\ref{powers}). The restrictions on $d$ are necessary.
We have $I^2(G)=0$, and odd-degree classes square to zero.
In the usual cross-product test one pairs classes with products of
cycles \cite[Section 2.3]{Loeh}. Here we use chains of bounded mass
whose boundaries tend to zero.

Sections~\ref{trees} and~\ref{ambient} prove Theorem~\ref{retract}.
The proof then branches. Sections~\ref{controlled}--\ref{geometry}
prove Theorem~\ref{realisation}. Sections~\ref{filtration}--\ref{module-section}
prove Theorem~\ref{dual}, distinguish scalar products from contractions
of vector-valued cocycles and construct a free module in the invisible
ideal. This second part uses only the free product construction of
Section~\ref{assembly-step} from the first.

\section{A free subgroup and its translates}\label{trees}

We use invariant bounded functions on $(n+1)$-tuples with the alternating sum of omissions as differential $\delta$. The cup product evaluates the first factor on $x_0,\ldots,x_p$ and the second on $x_p,\ldots,x_{p+q}$. Signed averaging over permutations gives a contractive cochain projection $\operatorname{Alt}$. On tuple chains, put $T=1-\operatorname{Alt}$ and $h_0=0$. Inductively prepend $x_0$ to the cycle $T\sigma-h_{n-1}\partial\sigma$ for $\sigma=(x_0,\ldots,x_n)$ to define $h_n\sigma$. This gives an equivariant homotopy from $T$ to zero with $\|h_n\|\le2+(n+1)\|h_{n-1}\|$. We may therefore alternate products and primitives.

We will use the following identity for families of pullbacks $f_Y,g_Y$ of cocycles of degrees $p,q\ge2$ by the same vertex maps. If $\delta h_{YZ}=f_Y$ for $Y\ne Z$, then
\begin{equation}\label{mixed}
 \Big(\sum_Y f_Y\Big)\smile\Big(\sum_Z g_Z\Big)
 -\sum_Y f_Y\smile g_Y
 =\delta\sum_{Y\ne Z}h_{YZ}\smile g_Z .
\end{equation}
We use it when the families are equivariant and each displayed sum has a uniform bound on the number of nonzero terms per tuple. Indeed it suffices to take the union of the supports on the tuple and its faces and apply Leibniz. The individual primitives need only be equivariant in the ordered pair.

\subsection{Normalization}
Write $L=*_{s\in S}\langle b_s\rangle$ for a free group of countable rank. Call each left coset of a cyclic factor a star. A cochain is normalized on stars if it vanishes on tuples lying in one star.

\begin{lemma}\label{normal}
For $n\ge3$ an alternating bounded cocycle $f$ admits a linear normalization $N_nf=f-\delta A_nf$ on stars with $\|A_nf\|\le\|f\|$ and $\|N_nf\|\le(n+2)\|f\|$. If $f=\delta b$ with $b$ alternating and bounded, $N_nf$ has a normalized primitive of norm at most $(n+1)(n+2)\|b\|$. In degree two there is a linear choice $N_2$ of normalized representatives depending only on the class, of norm at most twice its seminorm.
\end{lemma}
\begin{proof}
On a star insert an invariant mean of its cyclic factor as first vertex of $f$, transporting one fixed mean by left translation. Extend the result by zero to obtain $A_nf$. Distinct stars share at most one point and repeated vertices give zero. The cocycle equation gives $\delta A_nf=f$ on stars. For $f=\delta b$ apply the same procedure to the restrictions of $b-A_nf$, which are cocycles on stars. Subtract the coboundary of the extended local primitives. Their degree $n-2$ is positive, so extension is well defined. The cost is at most $(n+1)(\|b\|+\|f\|)$.

In inhomogeneous coordinates write $f=\delta q$ in degree two, using the ordinary cohomological dimension of $L$. Put $D=\|f\|$. Subadditivity of $q(g^k)+D$ and the lower bound $kq(g)-(k-1)D$ give
\[
 q^h(g)=\lim_{k\to\infty}q(g^k)/k,\qquad |q^h-q|\le D.
\]
This function is homogeneous on all cyclic groups and conjugacy invariant by the bounded defect inequality applied to inverses and conjugates. Expand $(xy)^k$ as $x^k$ followed by $k$ conjugates of $y$. Expansion costs at most $kD$, and replacing the conjugate values by $q^h(y)$ costs at most another $kD$. Division by $k$ gives $\|\delta q^h\|\le2D$. Changing the primitive adds a homomorphism, and adding a bounded function to $q$ leaves $q^h$ unchanged. Thus $N_2 f=\delta q^h$ has the required bound and is canonical. In homogeneous coordinates it sums $q^h$ along the three oriented edges, hence is alternating and vanishes on cosets of every cyclic subgroup.
\end{proof}

\subsection{Sparse translates}
Write $F_2=\langle a,b\rangle=N\rtimes\langle a\rangle$ where
\[
 N=*_{j\in\mathbb Z}\langle b_j\rangle,\qquad b_j=a^jba^{-j}.
\]
Indeed moving powers of $a$ to the right gives this normal form, and successive nonzero $b$-blocks of a reduced word in the factors are separated by nonzero powers of $a$. Choose $S=\{M5^j:j\ge1\}$ with $M$ a positive integer to be fixed later. By base five, a sum of three members determines the multiset of summands, including repetitions. The same holds for two summands. In particular two distinct indices determine at most one translate of $S$ containing them, by uniqueness of nonzero ordered differences.

Form the incidence tree of elements of $N$ and their stars, with a star centre labelled by its index $j$. The normal form proves that this is a tree. The action of $N$ by translation and of $a$ by shifting labels makes $\rho(ua^k)=u$ equivariant. Let $Y_0$ consist of the elements of $L$ and all their stars with labels in $S$. A translate $Y$ is determined by one of its group vertices and the shift $t_Y$ of its label set $t_Y+S$. The stabilizer of $Y_0$ is $L$, since $S$ has no nonzero period. Two distinct translates meet in at most one group vertex or a single full star. Indeed any common path uses only common labels.

Nearest projection $p_Y$ takes group vertices to group vertices since every star centre in $Y$ has all its neighbours there. For an invariant alternating cochain $c$ on $L$, transport it to $c^Y$ by a translating element and pull back by $p_Y\rho$ to obtain $c_Y$. The stabilizer makes this independent of choices.

\begin{lemma}\label{sparse}
For an alternating cochain $c$ of degree $n\ge2$ normalized on stars, at most $n+1$ translates contribute to $E_nc=\sum_Y c_Y$ on each tuple. Restriction to $L$ gives $c$. If distinct members of $S$ are more than $2R$ apart, each summand vanishes on tuples of word diameter at most $R$ in $a,b$.
\end{lemma}
\begin{proof}
Nonzero evaluation requires distinct projections. The median of the first three projected vertices then lies on all three original paths between the corresponding vertices $\rho(x_i)$, so is their fixed median. At a group median at least two of the three directions towards these vertices must stay in $Y$ for one edge. The two labels determine the shift and the median determines the translate. There are at most three pairs. At a cyclic median the entire star belongs to $Y$. Some projected vertex must lie outside it. The path to the corresponding original vertex supplies a second label after leaving the star and also a group vertex in $Y$. There are at most $n+1$ choices of witness.

The projection of $Y_0$ to another translate lies in a point or a star. Finally translate a short tuple to start at $1$. Reading the running exponent of $a$ shows that its convex hull after $\rho$ uses only labels in $[-R,R]$. Paths between distinct projections lie in that hull, so use at most one label of $t_Y+S$.
\end{proof}

The sum commutes with $\delta$ on this domain by finiteness on faces. Lemma~\ref{normal} therefore gives a section $E_nN_n$ on alternating cocycles, well defined on cohomology even for $n=2$, when no extension in degree one is available.

\begin{proposition}\label{treeproduct}
For normalized alternating cocycles $f,g$ of degrees $p,q\ge2$,
\[
 \operatorname{Alt}(E_pf\smile E_qg)-E_{p+q}\operatorname{Alt}(f\smile g)
 =\delta U,\qquad
 \|U\|\le(3p+1)(q+1)\|f\|\|g\|.
\]
The primitive vanishes on the short tuples of Lemma~\ref{sparse}.
\end{proposition}
\begin{proof}
For $Y\ne Z$ insert the point $p_Y(Z)$ as first argument of $f^Y$ if this projection is a point. Otherwise insert the invariant mean on the common star. The same mean on exponents works equivariantly since a shift preserves exponents and a change of origin translates them. Project the remaining $p$ vertices as before. The resulting $h_{YZ}$ has coboundary $f_Y$ and norm at most $\|f\|$.

Fix $Z$. In the point case append a fixed group vertex of $Z$ to the test tuple. Lemma~\ref{sparse} leaves at most $p+1$ choices of $Y$. In the star case write $j$ for the common label. Some $w=\rho(x_i)$ must project outside that star. The path from its centre towards $w$ leaves via a neighbour $z$ and a second label $k$ in $Y$ outside $t_Z+S$. Thus $z=p_Z(w)$ and $k$ is the first label from $z$ towards $w$. Both depend only on $Z,w$. Write
\[
 j=t_Z+s_c=t_Y+s_b,\qquad k=t_Y+s_a,\qquad
 k-t_Z=s_a+s_c-s_b .
\]
Neither positive summand equals $s_b$. Comparing two such representations by moving the negative terms across shows by three-term uniqueness that $s_b$ and the unordered pair $\{s_a,s_c\}$ are fixed. Thus $j$ has at most two choices, each determining $Y$ through $j,k,z$. This gives at most $2p$ further choices.

Take $U$ to be the alternation of the primitive in \eqref{mixed}. There are at most $q+1$ choices for $Z$ before alternation, and the factor $g_Z$ gives local vanishing on each permuted subtuple.
\end{proof}

\section{Multiplicative extension and restriction}\label{ambient}

By \cite[Theorem 5.4]{FPS} we may take a hyperbolically embedded subgroup $H=F_2\times K$ of $G$ with $K$ finite. We recall the projection estimates in the coned graph of \cite[Lemmas 2.8--2.9 and Proposition 3.4]{FPS}. For each left coset $B$ of $H$, let $c(B)$ be its cone vertex, $d_B$ its relative metric and $\pi_B$ nearest projection to $B$ in the graph. Relative balls of finite radius are finite. There is a constant $D>0$ with the following properties.
\begin{itemize}
\item For $x\ne c(B)$ the nonempty set $\pi_B(x)$ has relative diameter less than $D$. So does $\pi_B(C)$ for any other coset $C$.
\item Call $B$ relevant to $x,y$ if $\pi_B(x)\cup\pi_B(y)$ has relative diameter at least $2D$. For any three vertices $x,y,z$, including cone vertices, at most two cosets relevant to $x,y$ have $\pi_B(z)$ different from both $\pi_B(x)$ and $\pi_B(y)$.
\end{itemize}
Choose $R$ to bound the word lengths in $F_2$ of the projections of $h\in H$ with $d_H(1,h)<4D$. Fix $M$ so that Lemma~\ref{sparse} applies to this $R$. Call tuples of relative diameter less than $4D$ small. The pullbacks to $H$ of all extensions by $E$ and of the primitives in Proposition~\ref{treeproduct} vanish on small tuples.

\subsection{Choosing vertices}
For $x\ne c(B)$ select $r_B(x)\in\pi_B(x)/K$ equivariantly, depending only on the projected subset of $B/K$. Indeed the free group acts freely on nonempty finite subsets of itself, since a power of any stabilizing element fixes a point. Choose on orbit representatives in $H/K$ and transport to all cosets. This deterministic choice lets us pull back both factors of a product by the same map.

For an alternating cochain $u$ on $F_2$ of degree $n\ge2$ whose pullback vanishes on small tuples, set
\[
 u_B(x_0,\dots,x_n)=u^B(r_B(x_0),\dots,r_B(x_n)),\qquad T_nu=\sum_Bu_B ,
\]
where $u^B$ is its transport to $B/K$. On a tuple including cones exclude the corresponding cosets from the count. At most $2n$ terms contribute. Indeed, if no pair $x_0,x_i$ is relevant, all the chosen points lift to a small tuple by measuring from a single point of $\pi_B(x_0)$. For each relevant pair fix a third index. A nonzero value requires three distinct selected points, hence three different projections. The second projection estimate gives the bound. The same count
bounds the number of candidate cosets before evaluating $u$, since
small tuples and repetitions can be discarded for every $u$.
Likewise the count in Lemma~\ref{sparse} depends only on the tuple
once we discard repetitions and projections into a single star.

On group tuples $T$ commutes with the differential and restricts on $H$ to pullback from $F_2$, by the first estimate. For cocycles $u,v$ in this domain insert $r_B(c(C))$ into $u^B$ when $B\ne C$. For fixed $C$ the count with this extra cone leaves at most $2p$ cosets $B$ in degree $p$. With $q=\deg v$, alternation of \eqref{mixed} gives
\[
 \operatorname{Alt}(T_pu\smile T_qv)-T_{p+q}\operatorname{Alt}(u\smile v)
 =\delta W,\qquad \|W\|\le4pq\|u\|\|v\|.
\]

\begin{proof}[Proof of Theorem~\ref{retract}]
The section for $L$ is represented by $T_nE_nN_n\operatorname{Alt}$, omitting $T_n$ for $G=F_2$. For a coboundary in degree $n\ge3$ apply $T_{n-1}E_{n-1}$ to the normalized primitive of Lemma~\ref{normal}. In degree two the chosen representative is zero. For products of normalized representatives $f,g$ the primitive is $W+T_{p+q-1}U$ with $u=E_pf$, $v=E_qg$. Local vanishing ensures that $T$ is defined here. The alternated product on $L$ is already normalized and has degree at least four. Multiplication of the operator bounds gives the stated constants.

To check comparison, let $c$ be the normalized alternating cocycle on $L$. It has an ordinary alternating primitive $b$ since $L$ is free. If $n\ge3$, the restriction of $b$ to each model star is a cocycle of degree at least two on a cyclic group, hence has an ordinary invariant alternating primitive. Transport these primitives, extend by zero and subtract their coboundary from $b$. In degree two, $b$ in inhomogeneous coordinates is additive on each cyclic factor because $\delta b=c$ vanishes there. Subtract the homomorphism agreeing with $b$ on all free generators. In both cases the resulting primitive $b'$ vanishes on stars and still has coboundary $c$.

For degree one primitives one must justify the sums separately. On a fixed pair of group vertices, a nonzero term of $Eb'$ requires the path between the projections to traverse two successive distinct labels. That path is part of the given finite path. Each such pair of successive labels and its intermediate vertex determine at most one translate. Thus $Eb'$ is pointwise finite and still vanishes on short pairs. In the outer sum a contributing coset must be relevant to the pair. There are finitely many such cosets, by \cite[Lemma 3.2]{FPS}. Consequently $TEb'$ is an ordinary primitive, with the same argument on faces in all degrees.

Finally choose an epimorphism $\pi:L\to P$. Write $J_L$ for the section just constructed and put
\[
 J_P=J_L\pi^*,\qquad R_P=\mathcal D_\pi i^*.
\]
Here $\mathcal D_\pi$ is the contractive deflation of \cite[Theorem 3.1]{MZ}. In inhomogeneous coordinates it applies iterated means starting at the last variable. In a product the last $q$ means act on the second factor alone, then the first $p$ on the first factor. This proves multiplicativity without interchanging means \cite[Remark 4.2]{MZ}. The left inverse identity follows from $\mathcal D_\pi\pi^*=1$. All maps descend by their bounds, with the identity in degree zero and zero spaces in degree one. Comparison factors through reduction because a uniform limit of coboundaries vanishes on all finite cycles and hence is an ordinary coboundary by algebraic duality.
\end{proof}

\subsection{Simultaneous representatives}
For a countable family of cochains of one degree set
\[
 L(c)=\sup_x\sum_i|c_i(x)|,\qquad c[a]=\sum_i a_ic_i\quad(a\in\ell^\infty).
\]
Here $x$ ranges over tuples. We use $L(c)$ only for families, retaining $L$ for the free group.

\begin{lemma}\label{families}
For $n\ge2$ and $L(c)<\infty$ the chosen lifts $\widetilde c_i$ of cocycles on $P$ satisfy
\[
 L(\widetilde c)\le C_n L(c),\qquad
 [\widetilde c[a]]=J_P[c[a]]
\]
before reduction, with $C_n$ as in Theorem~\ref{retract}. On any subfamily $c_i=\delta b_i$ in degree $n\ge3$ the same lifts have primitives with $L(\widetilde b)\le 2(n-1)n(n+1)(n+2)L(b)$.
\end{lemma}
\begin{proof}
$L(c)$ is the supremum of the norms of finite signed sums, by choosing signs at one tuple. Thus every bounded linear operator on these cochains has the same bound on families for which finite signed sums belong to its domain. Apply this to the section on representatives and to the primitive construction, linear in the chosen primitives. The extension factors in degree $n-1$ cost $n$ and $2(n-1)$.

Write $d_i=\operatorname{Alt}\pi^*c_i$, $e_i=N_nd_i$. For $n\ge3$ the difference $d[a]-e[a]$ has bounded primitive $\sum a_i A_nd_i$. Hence $e[a]$ itself is an admissible normalized representative. This avoids passing a series through a finitely additive mean. In degree two $q-q^h$ is linear in $\delta q$ and bounded by its norm, so the same argument gives equality of classes. Moreover $e[a]$ vanishes on any pair of powers of the same element. Its ordinary primitive is therefore homogeneous and $e[a]=N_2(d[a])$. The possible nonzero terms of $E,T$ are determined by the tuple independently of $i$, so these sums commute with summation over $i$.
\end{proof}

\begin{proposition}\label{preserve}
$J_P$ carries invisible classes to invisible classes.
\end{proposition}
\begin{proof}
In degree two $\|b\|\le\|\delta b\|$ for bounded one-cochains by iteration on powers. The image of $\delta$ is closed, hence equals the annihilator of cycles by the closed range theorem. Suppose $n\ge3$. Use completed alternating tuple chains modulo translations, equivalently the alternating summand of bar chains. In $L$ let $A_*$ be the closed subcomplex generated by tuples on stars. In positive degrees it is the $\ell^1$-sum of the alternating complexes of the cyclic factors, since two distinct vertices determine their star whenever they have one.

For $m\ge2$ the operator $T_mE_m$ on normalized cochains is dual to a bounded map $Q_m$ into chains of $L$ modulo $A_m$. Indeed sum the projected tuples, discarding repetitions and tuples on stars. Small projected tuples give zero in the quotient by Lemma~\ref{sparse}, so at most $2m(m+1)$ terms remain. For $G=F_2$ omit $T_m$ and use the median bound $m+1$. Transport is independent of choices modulo translations. Testing against the whole dual gives $\partial Q_n=Q_{n-1}\partial$.

Every relative cycle lifts to an absolute cycle. For a representative $y$ put $z=\partial y\in A_{n-1}$. On the dual of $A$ the cyclic invariant means give a contraction of norm at most one in degrees at least two. Writing $s$ for this contraction, we have
$f(z)=(\delta sf+s\delta f)(z)=(s\delta f)(z)$ since $z$ is a cycle
of degree $n-1\ge2$. Hence $|f(z)|\le\|z\|_1\|\delta f\|$. By separation $z$ is in the closure of boundaries of the ball of radius $\|z\|_1$ in $A_n$. Halving the residual successively gives $w\in A_n$ with $\partial w=z$ and $\|w\|_1\le 2\|z\|_1$, since each residual is again a cycle. Now evaluate the normalized inflation of the given class on $y-w$ for a lift of $Q_n$ of any cycle. It vanishes by functoriality of $\ell^1$ chains under $\pi$, and the correction in $A_n$ contributes zero.
\end{proof}

\section{Real coefficients and controlled chains}\label{controlled}

We turn to Theorem~\ref{realisation}. The next two sections prove the following simplicial statement. All cochains in the statement are simplicial. No identification with bounded singular cohomology is intended.

\begin{theorem}\label{model}
Let $A$ be as in Theorem~\ref{realisation}. Fix $D\ge2$ and homogeneous bases $a_i$ of the positive degrees of $A$ through $D$. There is a countable ordered simplicial complex $K$ of dimension at most $D$, bounded cocycles $u_i$ of degrees $d_i=|a_i|$ and summable cycles $z_i$ of uniformly bounded mass with $u_i(z_j)=\delta_{ij}$ in equal degrees. For $d_i+d_j\le D$ there are bounded cochains $v_{ij}$ with
\[
 \delta v_{ij}=u_i\smile u_j-\sum_k c_{ij}^k u_k,\qquad
 a_i a_j=\sum_k c_{ij}^k a_k .
\]
The bounds on the cochains may depend on their indices.
\end{theorem}

We follow the procedure of adjoining generators in rational homotopy theory \cite[Sections 7--8]{Sullivan}. A change of field alone would not prove Theorem~\ref{model}. For example the discrete group $(\mathbb R,+)$ admits discontinuous additive maps. The chains used below recognize the usual real coordinate by admitting infinite sums within bounded intervals.

\subsection{Control on families}
In each degree the simplices of a simplicial set $Y$ have countably many real coordinates. A box imposes a finite bound on the absolute value of each coordinate, with no common bound required. Assume simplicial operators send boxes into boxes. Use the normalized chains
\[
 C_m^{\mathrm{ctr}}(Y)=\bigcup_R \ell^1\{\text{nondegenerate }m\text{-simplices in box }R\}.
\]
A bounded family of chains lies in one box and has uniformly bounded masses. Use induced bounds on subspaces and simultaneous bounded lifts on quotients, in particular on homology. We call a linear map bounded if it preserves bounded families and strict if every bounded family in its image admits bounded lifts. These lifts need not be linear. Strictness of the boundary means that boundaries in one box of bounded mass can all be filled in another common box with bounded mass.

Normalization, its section and homotopy, the Alexander--Whitney and shuffle maps and their homotopies preserve these bounds. In each degree their universal formulas use finitely many faces and degeneracies \cite[Sections 2--3]{DP}. They extend by absolute convergence. On pairs we take summable coefficients on pairs of simplices in a common box, allowing chains of infinite tensor rank.

For a countable-dimensional space $U$ its algebraic dual $U^\vee$ carries coordinatewise bounds in any basis. Every bounded linear map between two such duals is a transpose. Indeed if a scalar component did not depend on finitely many coordinates, it would take values of modulus at least $j$ on some $x_j$ vanishing on the first $j$ coordinates. This contradicts boundedness of the image of the family $(x_j)$. Splitting the underlying map on Hamel spaces and transposing proves strictness and gives the same product bounds on kernels, images and cokernels.

\begin{lemma}\label{pages}
Let an increasing filtration $F_p C$ with induced bounds start at zero for $p<0$ and be exhaustive and finite in each degree. Suppose the boundary is bounded and the induced differentials on the associated graded complex and each successive page are strict, with the quotient bounds on homology. Then the total boundary is strict. The stable page identifies with the associated graded of homology with bounded maps in both directions.
\end{lemma}
\begin{proof}
Suppress total degrees and put
\[
 Z_r^p=\{x\in F_p:\partial x\in F_{p-r}\},\qquad
 E_r^p=Z_r^p/(Z_{r-1}^{p-1}+\partial Z_{r-1}^{p+r-1})\quad(r\ge1).
\]
We show that bounded families in the denominator split as $u+\partial v$ with bounded $u,v$ in the indicated spaces. For $r=1$ lift a filling on the associated graded and subtract its boundary. Suppose the assertion holds at $r$. If $x\in Z_r^p$ represents a $d_r$-cycle, write $\partial x=u+\partial v$ with $u\in Z_{r-1}^{p-r-1}$, $v\in Z_{r-1}^{p-1}$ with control. Then $x-v\in Z_{r+1}^p$. This verifies the bounds for passage from homology of the page to the next page, the reverse bounds following by inclusion.

For $x$ in the next denominator lift its class on page $r$ under $d_r$ to a bounded representative $z\in Z_r^{p+r}$. Write $x-\partial z=u+\partial v$ using the induction hypothesis. Since $\partial u=\partial x$, now $u\in Z_r^{p-1}$ and $z+v\in Z_r^{p+r}$. This proves the assertion. Take $r$ large for the three adjacent total degrees. A boundary in $F_p$ now differs from a controlled boundary by a boundary in $F_{p-1}$. Descend to zero. For the last assertion take a bounded family of cycles in $F_p$
whose classes lie in filtration $p-1$. Each is the sum of a cycle
in $F_{p-1}$ and a boundary. This certifies membership in the stable
denominator without any bounds on that decomposition. Applying the
controlled splitting just proved gives bounded representatives in
$F_{p-1}$. Descending proves the assertion.
\end{proof}

\subsection{The additive group}
Let $V=\mathbb R^I$, $U=\mathbb R^{(I)}$ for finite or countable $I$. On homogeneous tuples modulo translation in $K(V,1)$ take coordinate diameters as box parameters. In positive degrees define
\[
 M_m[x_0,\dots,x_m]=\frac{(x_1-x_0)\wedge\cdots\wedge(x_m-x_0)}{m!}
 \quad\text{on }\Lambda^m U .
\]
These are integrals of constant forms on finite coordinate projections, so they kill boundaries and degeneracies. Use augmentation in degree zero.

\begin{proposition}\label{additive}
The moments identify $H_m(C_*^{\mathrm{ctr}}(K(V,1)))$ with $(\Lambda^m U)^\vee$ with bounded inverse. Boundaries admit controlled fillings.
\end{proposition}
\begin{proof}
Work first with unnormalized chains. Degree zero is immediate from the unique vertex. The proof in degree $m>0$ has three steps.

\smallskip
\noindent\emph{Rounding.}
For a subset $J$ of coordinates choose mesh sizes $L_i>0$ and phases $t_i$ modulo $L_i$. Round by
\[
 R_t(x)_i=L_i\lfloor(x_i+t_i)/L_i\rfloor-t_i\quad(i\in J)
\]
and leave the other coordinates unchanged. On the representative with $x_0=0$ let $Q_t$ round every vertex and put
\[
 P_t[x_0,\ldots,x_m]=\sum_{a=0}^m(-1)^a
 [x_0,\ldots,x_a,R_tx_a,\ldots,R_tx_m].
\]
The prism costs at most $m+1$ and increases diameters in $J$ by at most $2L_i$.

For a cycle $c$ of mass at most one with diameters $R_i$, and any $\epsilon>0$, finite averages can be chosen with
\begin{equation}\label{round}
 \|\overline Qc-c-\partial\overline Pc\|_1<\epsilon,\qquad
 \|\overline Qc-\pi_*c\|_1\le4\sum_{i\in J} R_i/L_i ,
\end{equation}
where $\pi$ zeros the coordinates in $J$. Indeed $R_t(x+a)=a+R_{t+a}(x)$, so only the face omitting $x_0$ changes the phase in the prism identity. Writing $d_0$ for this face recentered at zero, we have on each tuple $\sigma$
\[
 (Q_t-1-\partial P_t-P_t\partial)\sigma
 =(P_{t+x_1}-P_t)d_0\sigma .
\]
The term $P_t\partial c$ vanishes for the whole cycle before any truncation. Discard a tail of mass $<\epsilon/(8(m+1))$ for the estimate. For the remaining phase shifts $a_1,\ldots,a_h$ average over $t_0+\sum\nu_l a_l$, $0\le\nu_l<N$ with equal weights. Translation by each shift changes the probability by at most $2/N$ in $\ell^1$. Thus the finite part costs at most $2(m+1)/N$, and the tail at most twice its mass times $m+1$, independently of $t_0$.

For Haar distributed $t_0$ each shifted phase is uniform. Coordinate $i$ fails to become constant only if a grid point lies in its range, of probability at most $R_i/L_i$. Choose $t_0$ for which the absolute mass of failures averaged over the finite grid is at most twice the sum of these bounds. On success the rounded tuple agrees with the projection modulo translation. This proves \eqref{round}. Only a scalar sum of weighted indicators was integrated.

\smallskip
\noindent\emph{Finitely many coordinates.}
Rescale $j$ coordinates to the unit box and assume $M_mc=0$. Round all coordinates at mesh one. Then $b=\overline Qc$ belongs to the finite-dimensional span of integral tuples of diameters at most three. Write $b=c+\partial\overline Pc+e$. Thus $\|\partial b\|_1\le(m+1)\epsilon$ and $\|M_mb\|_\infty\le C\epsilon$. Projecting along a fixed complement of the joint kernel gives $b_0$ in that kernel with $\|b-b_0\|_1\le C'\epsilon$.

On the lattice $M_m$ induces the usual isomorphism $H_m(\mathbb Z^j;\mathbb R)=\Lambda^m\mathbb R^j$. Indeed each oriented coordinate torus is represented by the triangulated unit cube and its $m!$ terms each contribute $1/m!$ to the corresponding moment. Fix finite fillings of a basis of the joint kernel in the finite span. They give a filling $w$ of $b_0$ of bounded mass and diameters for $\epsilon\le1$. Hence
\[
 c=\partial(w-\overline Pc)+e',\qquad e'=b-b_0-e,\qquad
 \|e'\|_1\le(1+C')\epsilon .
\]
The remainder is a cycle of zero moments.

Affine barycentric subdivision $S$ commutes with translations and shrinks every coordinate diameter in degree $k$ by a factor at most $k/(k+1)$ by comparing barycentres of nested faces. There is a bounded prism $B_N$ from $S^N$ to the identity inside the original convex hulls. For one subdivision cone the difference corrected by the prism on the boundary to the barycentre, then sum the iterates. Choose $N$ first using the fixed filling diameters and the bound three in degrees $m,m+1$. Then choose $\epsilon$ with $((m+1)!)^N(1+C')\epsilon\le1/2$. Now
\[
 c=\partial\big(B_Nc+S^N(w-\overline Pc)\big)+S^Ne'
\]
lies entirely in the unit box and the residual cycle still has zero moments. Iteration after rescaling the mass gives a convergent filling of cost at most some $C_{m,j}$. Undoing the coordinate rescaling preserves that cost. Coordinates of radius zero can be omitted. If none remain, the
unnormalized complex is that of a point and prepending its vertex
contracts it in positive degrees.

\smallskip
\noindent\emph{Countably many coordinates.}
Set $b_1=1$, $b_j=2^{-j}/(1+C_{m,j})$ for $j\ge2$. Starting with $c_1=c$, let $c_j$ have zero moments and mass at most $b_j$. Apply \eqref{round} to the tail beyond $j$, making both errors at most $b_{j+1}/2$ by taking the averaging error small and choosing meshes with $R_i^{(j)}/L_i\le 2^{j-i}b_{j+1}/8$ for $i>j$, where $R_i^{(j)}$ are the current common radii. With $\pi_j$ the first $j$ coordinates,
\[
 c_{j+1}=c_j-\pi_{j*}c_j+\partial\overline Pc_j
\]
has mass at most $b_{j+1}$ and zero moments. Fill $\pi_{j*}c_j$ by $w_j$ at cost $C_{m,j}b_j$ without increasing those first diameters. The sum of $w_j-\overline Pc_j$ fills $c$ at cost at most $\sum_j(C_{m,j}+m+1)b_j$. Each radius increases only finitely often, and the increases can be chosen for the whole family.

Finally enumerate increasing $m$-indices $I_a$. Given bounds $B_a$ on the prescribed moments, choose $s_i\ge1$ with $\prod_{i\in I_a}s_i\ge2^a(1+B_a)$ by induction on the largest index. The oriented box on edges $s_i e_i$, $i\in I_a$, has opposite faces cancelling modulo translation, mass at most $m!$ and its only nonzero ordered moment is the product of those lengths. Scale by the required moment divided by the product and sum. This realizes the family in one box with bounded masses. Normalization preserves all conclusions by the controlled equivalence above.
\end{proof}

\subsection{Higher degrees}
Use $K(V,n)_l=Z^n_{\mathrm{norm}}(\Delta^l;V)$, with bounds on face values. Write $\Lambda(U[n])$ for the free graded-commutative algebra on $U$ in degree $n$. On an ordered face the Whitney form is
\[
 \omega_{i_0\ldots i_n}=n!\sum_{a=0}^n(-1)^a t_{i_a}
 dt_{i_0}\wedge\cdots\wedge\widehat{dt_{i_a}}\wedge\cdots\wedge dt_{i_n}.
\]
Write $W$ for the corresponding cochain map and $I$ for integration on faces. Both are natural under ordinal maps, with $IW=1$ \cite[Proposition 3.4 and Theorem 3.8]{Lun}. Send $u$ to $W(uc)$ for the tautological cocycle $c$, multiply as forms and integrate. For $n=1$ this gives the moments above.

\begin{proposition}\label{higher}
For $n\ge1$ these moments give a bounded isomorphism with bounded inverse
\[
 H_m(C_*^{\mathrm{ctr}}(K(V,n)))\cong
 \big((\Lambda(U[n]))^m\big)^\vee .
\]
The boundary is strict.
\end{proposition}
\begin{proof}
Induct from Proposition~\ref{additive}. For $n\ge2$ form the bisimplicial additive group $B_{p,q}=K(V,n-1)_q^p$ with the horizontal nerve structure. We use Eilenberg--Zilber twice, first on the vector spaces themselves, then on chains freely generated by their elements.

Horizontal additive normalization is concentrated in degree one. Indeed in higher degrees the last and penultimate faces together have zero common kernel. Vertical normalization of $K(V,n-1)$ gives $V[n-1]$ by Dold--Kan. Thus the normalized diagonal is chain homotopy equivalent to $V[n]$. By \cite[2.9, 2.15, 3.6, 3.22 and 3.31]{DP} this gives simplicial homotopy equivalences with $K(V,n)$. Choose the linear maps and homotopies first for one real coordinate, where each degree is finite dimensional, and repeat them coordinatewise. Their induced maps and prisms on free chains preserve bounds. A bounded chain homotopy equivalence transfers strictness by mapping a boundary across, filling, mapping back and adding the homotopy on the boundary.

Now apply the free-chain equivalence to the diagonal. Filter the total complex by $p$, normalizing vertically and using $\partial_h+(-1)^p\partial_v$. The vertical normalization homotopy takes the same sign and commutes before signing with horizontal faces. By induction the vertical boundary is strict and
\[
 E^1_{p,q}=\big((\Lambda((U^{\oplus p})[n-1]))^q\big)^\vee .
\]
On the algebraic side horizontal cofaces insert units at the ends and substitute $u\otimes1+1\otimes u$ internally, by naturality of Whitney forms. Normalize this cosimplicial complex before taking the dual of its cohomology. The normalized complex is the cobar complex on $\Lambda(U[n-1])$, with one augmentation ideal per slot and the alternating reduced coproduct. Duality over a field is exact and the transpose argument preceding Lemma~\ref{pages} gives strictness.

Fix the multiplicities of individual generators. Each such computation involves finitely many generators and finite dimensions in each bidegree. Dualizing gives the reduced bar of the graded dual algebra. The dual basis of powers of an even generator satisfies $b_i b_j=\binom{i+j}{i}b_{i+j}$, a polynomial algebra after factorial rescaling. An odd generator gives an exterior algebra. Resolve the augmentation by multiplication by the generator once for a polynomial factor and repeatedly for an exterior factor, where kernel and image are both the augmentation ideal. Tensor these resolutions over the field. After augmentation the differentials vanish. To compare with the reduced bar, let $R$ be the graded dual algebra on the chosen finite set and $\bar R=\ker\varepsilon$ its augmentation ideal. The augmented resolution with terms $R\otimes\bar R^{\otimes p}$ contracts by
\[
 a\otimes w\longmapsto 1\otimes(a-\varepsilon(a)1)\otimes w
\]
and the unit in degree $-1$. Tensoring over $R$ with the ground field therefore computes the same multigraded Tor groups. Thus $p$ occurrences give one dimension in bidegree $(p,(n-1)p)$, with repetitions allowed exactly for even $n$. On chains take the product over multidegrees. Higher differentials vanish since total degrees are multiples of $n$. Lemma~\ref{pages} gives strictness and only one filtration level survives per total degree.

To identify the pairing, the $n$-simplex with top value $e_i$ gives a normalized cycle, since its faces are degenerate. Shuffle $p$ such cycles and add the factors in the simplicial group. Each tautological form pulls back to the sum from the factors. Precisely one form per factor must occur. Integration over the shuffle triangulation gives the diagonal pairing on ordered monomials with entries the products of factorials of multiplicities. This proves the identification on each finite coordinate set. The scalar choices in the diagonal equivalence commute with finite coordinate projections. On the unique surviving filtration quotient a projection drops just the multidegrees using omitted indices. Thus both the finite moment maps and their inverses commute with restriction. They give the full product isomorphism, since each inverse coordinate uses only the finite list of moments on its own support.
\end{proof}

\section{Adjoining generators and imposing relations}\label{extension}

We now allow the tautological cochains of Section~\ref{controlled} to have prescribed coboundaries. Let $B$ be a nonnegative commutative differential graded real algebra of countable dimension. Suppose $Y$ has one vertex and the box structure above. Let $\rho:B\to\Omega_{\mathrm{poly}}(Y)$ be a morphism to polynomial forms on standard simplices compatible with faces and degeneracies. For each element and simplicial degree we require bounded polynomial degree in the barycentric variables and coefficients polynomial in finitely many simplex coordinates. Assume that boundaries admit controlled fillings and integration gives bounded isomorphisms with bounded inverses
\[
 H_m(C_*^{\mathrm{ctr}}(Y))\longrightarrow H^m(B)^\vee.
\]
We call these the two control properties.

\begin{proposition}\label{attach}
Let $n\ge2$ and let $b_i\in B^{n+1}$ be a countable family of closed elements. Put $B'=B\otimes\Lambda(y_i)$ with $|y_i|=n$ and $dy_i=b_i$. There is an extension of the model with the two control properties for $B'$.
\end{proposition}
\begin{proof}
Over $\sigma\in Y_l$ take all normalized $n$-cochains $c$ on $\Delta^l$ with values in $V=\mathbb R^I$ satisfying
\[
 \delta c_i=I(\rho(b_i)|_\sigma).
\]
The right hand side is closed by Stokes, so the solutions form a nonempty torsor for $K(V,n)_l$. The pairs form a simplicial set $E$ by pullback, with box bounds on both entries. With Dupont's natural homotopy $dh+hd=1-WI$ (take $h=-k$ in \cite[Theorem 4.3]{Lun}), define
\[
 \rho'(y_i)|_{(\sigma,c)}=W(c_i)+h(\rho(b_i)|_\sigma).
\]
Its derivative is $\rho(b_i)|_\sigma$. The formula is natural also for degeneracies and preserves the polynomial condition. Use pullback on $B$.

\smallskip
\noindent\emph{The fibre calculation.}
Filter the chains of $E$ by the nondegenerate dimension $p$ of the projection. For each nondegenerate $\sigma$ of dimension $p$ choose a solution $c_\sigma$ by the same finite-dimensional linear section of the coboundary on $\Delta^p$ in every coordinate. The trivialization over this simplex is
\[
 (\theta,f)\longmapsto(\sigma\theta,\theta^*c_\sigma+f),
 \qquad \theta:[l]\to[p],\quad f\in K(V,n)_l .
\]
Only surjective $\theta$ survive in the associated graded. Uniqueness of degeneracy decomposition identifies the normalized terms with the relative chains of
\[
 (\Delta^p\times K(V,n),\partial\Delta^p\times K(V,n))
\]
summed over $\sigma$ with total mass bounded and one common box. Indeed a simultaneous degeneracy of the pair is exactly a degeneracy upstairs, since the base surjection must factor through it. For the inverse bound recover $\sigma$ from $\sigma\theta$ by
a monotone section of the surjection $\theta$, then subtract
$\theta^*c_\sigma$ from the cochain upstairs. There are finitely
many ordinal maps for fixed $p,l$, and the linear sections defining
$c_\sigma$ preserve boxes.

Relative Alexander--Whitney and shuffle reduce each component to fibre chains shifted by $p$ with differential $(-1)^p\partial$. The vertical boundary is strict even on the sum. Divide each nonzero component of a family of boundaries by its mass. Their images under Alexander--Whitney have simultaneous fillings by Proposition~\ref{higher}. If $1-\mathrm{sh}\,\mathrm{AW}=\partial K+K\partial$ and $\partial w=\mathrm{AW}\,x$ in the shifted complex, use $Kx+\mathrm{sh}\,w$ for the component $x$. Rescale and sum.

The next two steps require different bounds. In the fibre direction
we must realize all rows in a single box. In the base direction the
columns may have different mass bounds but must share a box.

More precisely, $E^1_{p,q}$ consists of matrices $(a_{\sigma l})$ with columns indexed by monomials of fibre degree $q$. Each column is a summable normalized base chain. All columns lie in one base box, with a mass bound $M_l$ for each column separately, uniform over the family. Necessity follows by evaluation of the fibre moments in one box. For sufficiency enumerate the columns from one and set
\[
 \lambda_\sigma=\sum_l 2^{-l}|a_{\sigma l}|/(1+M_l).
\]
Their sum over rows is at most one. For nonzero rows the prescribed moments $a_{\sigma l}/\lambda_\sigma$ have bounds $2^l(1+M_l)$ independent of the row and matrix. Use Proposition~\ref{higher} to realize these by cycles of uniformly bounded mass in one fibre box, then multiply by $\lambda_\sigma$ and shuffle with the base simplex. This proves the claimed description even for infinitely many columns.

\smallskip
\noindent\emph{The base differential.}
Represent each row by the shuffle of the base simplex with a fibre cycle in the chosen trivialization. Before passage to relative chains its boundary is the shuffle of the boundary of the base simplex with that cycle. A degenerate face of the base drops filtration by at least two. On a nondegenerate face $\tau$ the trivializations differ by translation by $c_\sigma|_\tau-c_\tau$, a map $\Delta^{p-1}\to K(V,n)$. Contract its argument to vertex zero by the ordered map $(i,0)\mapsto0$, $(i,1)\mapsto i$. Since the fibre has one vertex, applying this homotopy only to the translating term gives a homotopy of relative pairs to the identity. Its prisms are controlled by the choices of solutions. Thus $d_1$ is the usual base boundary on each column.

Divide column boundaries by $1+M_l$, fill simultaneously in the base and undo the scaling. This proves strictness and identifies the kernel of passage to column homology. Conversely let $N_{hl}$ bound a family of desired homology coordinates on basis elements $e_h$ of $H^p(B)$. Take
\[
 w_l=(1+\max_{h\le l}N_{hl})^{-1}
\]
over existing indices, with empty maximum zero. For each $h$, $\sup_l w_lN_{hl}<\infty$. Realize the scaled columns simultaneously by base cycles and divide by $w_l$. This yields, with bounds in both directions,
\[
 E^2_{p,q}=\big(H^p(B)\otimes\Lambda(y_i)^q\big)^\vee .
\]
Each $d_r$ is bounded on the quotient of filtered representatives. Starting at $r=2$, its source and target are duals of countable-dimensional spaces with coordinatewise bounds. Thus $d_r$ is strict and its homology is again such a dual. The induction in Lemma~\ref{pages} identifies the bounds on page $r+1$ using strictness only through $d_r$. This proves strictness on every page and hence controlled filling in the total complex.

\smallskip
\noindent\emph{Identification by integration.}
Filter $B'$ decreasingly by base degree. Its first differential comes from $B$, since differentiating a new generator raises base degree by $n+1$. By Stokes, integration defines a chain map from $C_*^{\mathrm{ctr}}(E)$ to the degreewise algebraic dual $(B')^\vee$ with the transposed differential. It preserves filtration for $F_p(B')^\vee=(F^{p+1}B')^\perp$. A base form of degree $p$ vanishes over projections of dimension less than $p$. Over a trivialized $p$-simplex the form of $y_i$ is the sum of a base term $W(c_{\sigma,i})+h\rho(b_i)|_\sigma$ and the tautological fibre form. Against a base $p$-form only the latter survives. Integration on the shuffle therefore gives exactly the base integral times the fibre moment. Thus the pairing on page two is the displayed duality.

The pairings commute with differentials by evaluation on filtered representatives. Exactness of algebraic duality and the transpose splittings propagate the identification to the stable page. To pass to the total groups lift bases of the graded cohomology pieces to filtered cocycles. Their evaluation on chains of lower filtration vanishes. Solve first for the highest filtration piece of a prescribed functional, lift by Lemma~\ref{pages}, subtract its evaluations and descend. Each evaluation on a bounded family stays bounded by the polynomial condition. There are finitely many steps per degree, giving the inverse bounds and, by the same triangular argument, injectivity.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{model}]
Start with $B_1=\mathbb R$ and a point. Regard $A$ as having zero differential. Suppose $B_{n-1}\to A$ induces an isomorphism through degree $n-1$ and an injection in degree $n$. Adjoin closed generators of degree $n$ for a basis of a complement of the image in $A^n$. Also choose cocycles representing a basis of the kernel in degree $n+1$ and adjoin generators of degree $n$ with these differentials, mapping them to zero in $A$. No product of a new generator with a positive-degree element occurs through $n+1$, since degree one is zero. Independence of the chosen kernel classes prevents new closed combinations of the latter generators modulo old elements. This gives exactly the required isomorphism through $n$ and injection in degree $n+1$. Every stage has countable dimension and Proposition~\ref{attach} applies.

Stop at $D$ and choose closed representatives $\alpha_i$ of $a_i$ and elements $\beta_{ij}$ with $d\beta_{ij}=\alpha_i\alpha_j-\sum c_{ij}^k\alpha_k$ through degree $D$. Coordinate functionals dual to the basis are a bounded family on cohomology. The two control properties supply simultaneous cycle representatives $z_i$ of bounded mass in a common box per degree. Generate a simplicial subset from their countable supports and the vertex. It is countable of dimension at most $D$. In each degree it lies in one box since only finitely many ordinal maps from that degree to the original degrees occur. The cochains $u_i=I\rho(\alpha_i)$ and $I\rho(\beta_{ij})$ restricted to this subset are bounded.

For closed forms $\omega,\eta$ representing the two factors let $\Phi$ integrate their exterior product on the product simplicial set. It is bounded on the degree in question. With $\Delta$ the diagonal, the shuffle triangulation gives
\[
 \Phi\Delta_*=I(\omega\wedge\eta),\qquad
 \Phi\,\mathrm{sh}\,\mathrm{AW}\,\Delta_*=I\omega\smile I\eta .
\]
Indeed only the bidegree of the forms contributes by dimension. Thus $v_{ij}=I\rho(\beta_{ij})-\Phi K\Delta_*$ works by the homotopy identity above.

Finally retain all simplices through degree $D$ as semisimplicial
cells. Even a simplex that was degenerate in the original set now
has its own cell. Lift the cycles by the normalization section and pull cochains back by the quotient. Products are preserved since an adjacent repetition belongs to the front or back face. Subdivide barycentrically twice. The first subdivision has flags with incidences, whose vertices have distinct original dimensions. Thus no distinct faces within one flag are identified. In the second subdivision each flag is determined by its vertices, yielding an ordinary simplicial complex. At each subdivision order the vertices by dimension of the cells they represent, breaking ties arbitrarily. At each step the last-vertex map uses local face indices, sending a repeated index to a degenerate simplex, interpreted as zero on normalized chains. Here degeneracies are freely adjoined to the semisimplicial set,
so only the newly adjoined degeneracies are discarded. This map preserves products and takes the subdivision chain to the original chain, since only the flag of successive initial faces survives with positive sign. Pull cochains back and subdivide cycles. The additional mass factor is at most $((D+1)!)^2$.
\end{proof}

\section{From simplicial relations to groups}\label{geometry}

Fix $D$. Truncate each $z_a$ to finite chains $z_{a,l}$ converging in mass. Then $\partial z_{a,l}\to0$ in mass and $u_i(z_{a,l})\to\delta_{ia}$ in the same degree. We work on the finite subcomplexes generated by these chains. Every estimate up to the final rescaling must be independent of the finite piece.

\subsection{Blocks}
Write $K'$ for one such piece. Use the same colored $D$-simplex as model throughout. The final subdivision in Section~\ref{extension} already colors
each vertex by the dimension of the cell it represents. These colors
are distinct on each simplex. Use the same triangulation on every
copy of a given colored face. Strict hyperbolization gives a compact locally $\mathrm{CAT}(-1)$ polyhedron $M$ and, after triangulation, an ordered simplicial map $p:M\to K'$ and a chain map $B$ with
\[
 p_*B=1,\qquad \|B\|\le C_D .
\]
We detail the uniformity of the orientation-chain construction of \cite[Sections 1c--1d]{DJ}.

Use the whole functor of \cite[Corollary 6.2, Proposition 7.1, Lemma 7.5 and Theorem 7.6]{CD}. For each original face $\sigma$ take its cubical subcomplex in the first stage and the inverse image of that subcomplex under the fibre-product projection in the second. In the first stage the cut cylinder of \cite[Section 4c]{DJ} has boundary the cubical model of the boundary of the simplex. The cubical projection of \cite[Lemma 7.5]{CD} permits the fibre product in the second stage. The fibre product with the fixed hyperbolization piece preserves intersections and unions. Orientability follows from \cite[Section 2, condition (4), and Theorem 7.6]{CD}. The normal links in the second stage are those of the cubical model, so the compact block of $\sigma$ has boundary precisely the union of the facet blocks. Vertex blocks are points. These claims concern the blocks of the original faces, which may consist of many chambers.

Triangulate the finite model respecting all faces, coning from invariant interior centres in increasing dimension of hyperbolic cells. Use common subdivisions under the finitely many face identifications and subdivide again if necessary to remove internal identifications. The colors transport these choices and only finitely many simplex shapes occur. Send each vertex to a vertex of the least original face carrying it. Order vertices by image, breaking ties arbitrarily. This defines $p$ and preserves normalized products under pullback.

Fix orientations on the components of the top block of the single colored model, before assembling the pieces. Induce orientations on facets by boundary orientation times the corresponding incidence sign. In codimension two the two intermediate facets contribute opposite boundary orientations and opposite products of incidence signs. Thus adjacent exchanges along a flag give the same choice, including on disconnected faces. The induced vertex signs agree by augmentation of the boundary of each edge block. Reverse all signs if necessary. Transport these choices by the colors, correcting the sign for the vertex order. The oriented sum $B\sigma$ of the top simplices of each block now commutes with boundary. Its image is supported in $\sigma$, hence in that degree a multiple of $\sigma$. Induction from the vertices using the boundary gives coefficient one. The largest number of top simplices in a model block bounds the norm, including on pieces of mixed dimension.

\subsection{A chain map on tuples}
Work in the universal cover of a component, which is $\mathrm{CAT}(-1)$ by \cite[Chapters II.1 and II.4]{BH}. For its vertex set $V$ let $V_*$ send an ordered simplex to its tuple of vertices, lifting the order within each simplex from the base. On arbitrary tuples $x$ of vertices take the geodesic simplex $g_x$ formed by successive cones from the first vertex with linear radial parameter. This respects faces and is Lipschitz for each tuple by convexity. Use barycentric coordinates on each cell obtained by normalizing the hyperboloid interpolation of its vertices. They agree on faces and, extended by zero off the stars, have uniformly bounded Lipschitz constants by the finite shapes and length metric. With the associated Whitney forms put
\[
 S_kx=\sum_{\dim\sigma=k}\left(\int_{g_x}\omega_\sigma\right)\sigma .
\]
The sum is finite by compactness and local finiteness. Stokes applied to the Lipschitz coordinate map and smooth polynomial forms in the ambient coordinate space gives $\partial S=S\partial$ by $dW=W\delta$. Indeed only finitely many coordinates occur on the image.
Interpolate the coordinate map affinely on face-compatible subdivisions
of the parameter simplex with mesh tending to zero and uniformly
bounded aspect ratios. The derivatives are uniformly bounded and
converge almost everywhere to the derivative of the map, by linear
approximation at differentiability points. The same holds separately
for tangential derivatives on each face. Stokes on the small simplices
and dominated convergence give the asserted formula.
Nonface terms vanish almost everywhere since a zero coordinate has zero differential almost everywhere on its zero set. This includes $S_D\partial=0$ in degree $D+1$. Segments inside a lifted simplex are local and hence global geodesics. Thus $SV_*=1$ by support and induction on the boundary, starting at vertices.

\begin{lemma}\label{mass}
For $k\ge2$, $\|S_k\|\le C_{D,k}$ independently of the finite piece.
\end{lemma}
\begin{proof}
The sum of absolute integrands is bounded by a fixed multiple of the metric $k$-Jacobian. Indeed partition the parameter simplex by the relative open cell containing the image. At density points of each part differentiate using Lipschitz extensions of cell coordinates. Increments can be approximated inside the part to first order by density, so the infinitesimal metric there is the pullback of the cell metric. At most $D+1$ coordinates participate, and the exterior power estimate uses only their common Lipschitz bound. It suffices to bound the parametrized volumes with multiplicity.
We give the comparison argument for the piecewise hyperbolic metric,
following the coning estimate in the smooth case
\cite[pp.~18--19]{Gromov}.

For a triangle let $o$ be the apex, $\gamma(s)$ the unit-speed base and $R(s)=d(o,\gamma(s))$. If the base contains $o$ the area vanishes. Otherwise at fixed radial distance $u$ the transverse speed is at most
\[
 \frac{\sinh u}{\sinh R(s)}\sqrt{1-R'(s)^2}.
\]
Indeed for the comparison angle $\theta$ at $o$ between rays at $s,s+h$,
\[
 1-\cos\theta=
 \frac{\cosh h-\cosh(R(s+h)-R(s))}{\sinh R(s+h)\sinh R(s)} .
\]
At radius $u$ the hyperbolic cosine of comparison distance is $1+\sinh^2u(1-\cos\theta)$. Expanding to second order proves the estimate. The radial speed is one, so integration in $u$ gives at most $\tanh(R/2)\sqrt{1-R'^2}$.

Midpoint comparison gives
\[
 \cosh R(s+h)+\cosh R(s-h)\ge2\cosh h\cosh R(s).
\]
Thus $(\cosh R)''\ge\cosh R$ distributionally. The convex $1$-Lipschitz function $R$ satisfies $R''\ge\coth R(1-R'^2)$ almost everywhere. Where $|R'|<1$ the derivative of the monotone function $\arcsin R'_+$ is at least $\sqrt{1-R'^2}$ almost everywhere. Elsewhere the integrand vanishes. Singular variation is nonnegative, so the area is at most $\pi$.

For a $k$-dimensional base, $k\ge2$, apply the same comparison to nearby base images in each direction, dropping the favorable radial difference. The tangential length ratio is at most $\sinh u/\sinh R$, first on rational directions and then by continuity. The resulting inequality of quadratic forms bounds the tangential
Jacobian by the $k$th power of this ratio times the base Jacobian,
by taking determinants. Taking the exterior product with the unit radial vector cannot increase the resulting norm. Change from fractional radius to distance on $R>\epsilon$ and exhaust. Where $R=0$ the cone is constant and contributes zero. The volume factor is at most
\[
 \int_0^R(\sinh u/\sinh R)^k\,du\le\int_0^R e^{-k(R-u)}\,du\le1/k.
\]
Thus the volume in degree $m\ge2$ is at most $\pi/(m-1)!$.
\end{proof}

\subsection{Products without an edge estimate}
For comparison, Bucher and Frigerio \cite[Theorem 1 and Section 4]{BF}
show that classes from bounded top-degree forms on manifolds admitting
a bounded straightening annihilate all positive-degree classes.
Here we need a comparison of products also below the top degree.
We cap with the first cocycle before interpolating between the two
products. This keeps every occurrence of $S_k$ in degree $k\ge2$.

For an invariant bounded simplicial cocycle $\alpha$ of degree $p\ge2$ and an invariant bounded tuple cocycle $\beta$ of degree $q\ge1$, put $N=p+q$. Write $A_k=\alpha\frown S_k(x_0,\dots,x_k)$, evaluating on the front $p$-face and retaining the tail starting at vertex $p$. Let $*$ concatenate lists, allowing the empty list. For $k=p+j$, $0\le j<q$, put
\[
 E_j(x_0,\ldots,x_{N-1})=\beta(A_k*[x_k,\ldots,x_{N-1}]).
\]
In this expression $A_k$ is read as vertex tuples. Then
\begin{equation}\label{tel}
 \delta\sum_{j=0}^{q-1}(-1)^{p+j}E_j
 = S^*\alpha\smile\beta-S^*(\alpha\smile V_*^*\beta).
\end{equation}
The primitive costs at most $\|\alpha\|\|\beta\|\sum_{j<q}C_{D,p+j}$ with $S_k=0$ for $k>D$.

To check the endpoints let $\partial^+$ send a vertex to the empty list and agree otherwise with boundary in positive degrees. Put $B_k=\beta((\partial^+ A_k)*[x_k,\ldots,x_N])$. In $\delta E_j$ complete the omissions through $k$ by adding and subtracting omission $k+1$. The cap of the completed boundary is $(-1)^p\partial A_{k+1}$ by $\delta\alpha=0$. The remaining terms are $(-1)^k\beta(A_k*\partial^+[x_k,\ldots,x_N])$. Applying $\delta\beta=0$ and the concatenation boundary sign $(-1)^{\deg A_k+1}$ gives $\delta E_j=(-1)^p(B_{k+1}+B_k)$. Now $B_p=S^*\alpha\smile\beta$, and applying the same boundary rule to the one-vertex tail gives $B_N=(-1)^q S^*(\alpha\smile V_*^*\beta)$. This proves \eqref{tel} even across the cutoff $D$.

Set $\beta=S^*\gamma$. Since $SV_*=1$, for $\alpha=p^*u_i$ and $\gamma=p^*u_j$ we need only add $S^*p^*v_{ij}$ to the primitive if the total degree is at most $D$. Here $p^*$ denotes pullback by the simplicial map. In higher total degrees the simplicial product vanishes. All operators used on primitives have degree at least two.

\subsection{Assembly}\label{assembly-step}
We record the free product operation also used below. In the incidence tree of a free product and its factor cosets (labelled by the factor), project a group element to the neighbour of a coset vertex $Y$ towards that element. Pull an alternating cochain on the corresponding factor back by this projection after translation. In degree at least two sum over cosets. At most one term survives, since three distinct projections force $Y$ to be the median of the first three vertices. The sum restricts to the prescribed cochains and commutes with the differential. For products insert in the first factor the neighbour of $Y$ towards $Z$ for $Y\ne Z$. Given $Z$, this is the projection onto $Y$ of any fixed element of $Z$. The same median argument on the enlarged tuple leaves at most one $Y$ for the primitive in \eqref{mixed}. Thus uniformly bounded families of product relations with uniformly bounded alternating primitives extend, using alternation on products.

\begin{proof}[Proof of Theorem~\ref{realisation}]
On each component of each hyperbolized piece restrict the tuple cochains to one orbit and alternate, obtaining group cocycles $f_{i,M}$. Replacing a factor by a cohomologous one changes a product by a coboundary with controlled primitive, by Leibniz and the alternation homotopy. Replace the factors successively and alternate the resulting identity. More precisely, we get an alternating primitive for
\[
 \operatorname{Alt}(f_{i,M}\smile f_{j,M})-\sum_k c_{ij}^k f_{k,M}
\]
with a bound uniform over all pieces for fixed $D,i,j$. The sum is omitted above the cutoff.

Lift $Bz_{a,l}$ simplex by simplex to vertex tuples modulo deck transformations. Send these tuples equivariantly to the chosen orbit by a retraction and denote the resulting bar chains by $w_{a,l,M}$, indexing components separately. Their total mass is bounded and their total boundary mass tends to zero. For two vertex maps $a,b$ the prism on $(x_0,\ldots,x_k)$ is the sum of $(ax_0,\ldots,ax_i,bx_i,\ldots,bx_k)$ with signs $(-1)^i$. Its norm is at most $k+1$ regardless of displacement. Applying it to the boundary before projection, then using the alternation homotopy, gives
\[
 \sum_M f_{i,M}(w_{a,l,M})=u_i(z_{a,l})+o(1).
\]
Here we used $SV_*=1$ and $p_*B=1$ before projecting. In degree $d$ the error is bounded by $(d+\|h_{d-1}\|) C_{D,d}\|u_i\| C_D\|\partial z_{a,l}\|_1$, using the tuple homotopy of Section~\ref{trees} and $\|B\|\le C_D$.

Take a single free product $\Lambda$ over all $D,a,l$ and components, keeping separate copies of isomorphic factors. Declare generators of degrees exceeding $D$ zero on that piece. Enumerate the basis elements and binary relations together. Choose $0<t_D\le1$ so that the first $D$ bounds are at most one after multiplying the cocycles by $t_D^{d_i}$ and the primitives by $t_D^{d_i+d_j}$. Homogeneity preserves each relation. Each fixed bound is now uniform, since only finitely many initial values remain. The free product construction extends the diagonal primitives, and the mixed primitives cost at most the product of the two uniform cocycle bounds. We obtain a unital homomorphism to $H_b^*(\Lambda)$.

For a nonzero homogeneous combination $\sum c_i a_i$ of degree $d$ fix $a$ with $c_a\ne0$ and fix a single $D\ge d$. The chains above included into $\Lambda$ give limiting evaluation $t_D^d c_a\ne0$. Any bounded coboundary has limiting evaluation zero, as does a uniform limit of such coboundaries by the common mass bound. This proves reduced injectivity. Apply Theorem~\ref{retract} to the countable group $\Lambda$.
\end{proof}

Countability cannot simply be replaced by dimension at most the continuum. Take degree two equal to $\mathbb R^{\mathbb N}\oplus\bigoplus_j\mathbb R y_j$, degree four equal to $\mathbb R z$, and $xy_j=x_j z$ for sequences $x$, with all remaining positive products zero up to commutativity. Adjoin a unit. In any reduced embedding the induced norm would satisfy $|x_j|\|z\|\le\|x\|\|y_j\|$. Taking $x_j=j\|y_j\|$ contradicts this inequality.

\section{Two filtrations by products}\label{filtration}

We return to Theorem~\ref{retract}. Write $D_r^n$ for the span in $H_b^n$ of products of $r$ positive-degree classes. For two factors one can also start with a bounded function of two
blocks of variables, a cocycle in each block separately, without
requiring a finite sum of separated products. This gives the following
larger space $J_r^n$ for $r$ blocks. In inhomogeneous coordinates take bounded real functions on
\[
 G^{p_1}\times\cdots\times G^{p_r},\qquad p_h>0,\quad\sum p_h=n,
\]
closed separately in each block. Concatenate the arguments and take the span of the resulting classes. Indeed the full differential on a concatenation is the sum of the block differentials with signs $(-1)^{p_1+\cdots+p_{h-1}}$, since the two terms at each join cancel. A bounded primitive in one block closed in the others thus gives a primitive of the concatenation.

Equivalently these functions contract Banach-valued cocycles with trivial action by bounded multilinear forms. For the completed bar chains $C_p$ modulo translations, the class of an elementary chain in $C_p/\overline{\partial C_{p+1}}$ defines a universal cocycle. Extend the function multilinearly by absolute summation and use separate closedness to descend in each argument. Both filtrations decrease by merging blocks, $D_r^n\subset J_r^n$, and $J_r^n=0$ for $2r>n$ because bounded homomorphisms to the reals vanish.

\begin{theorem}\label{lengths}
Let $1\le s\le r$, $n\ge2r$, $d=n-2r+2$, and write
\[
 B_{s,r}^n=D_{s+1}^n+J_{r+1}^n .
\]
For every countable $\Gamma$ and every $G$ as in Theorem~\ref{retract} there are bounded maps
\[
 H_b^d(\Gamma)\xrightarrow{L}H_b^n(G)\xrightarrow{T}H_b^d(\Gamma),
 \qquad TL=1,\quad T(B_{s,r}^n)=0 .
\]
Each value of $L$ belongs to $J_r^n$ and is a single product of $s$ classes with the last $s-1$ factors fixed. Consequently $\overline H_b^d(\Gamma)$ is isomorphic to a complemented subspace of $\overline H_b^n(G)/\overline{B_{s,r}^n}$.
\end{theorem}

A bar over a filtration space denotes closure of its image after reduction. The construction has two independent tests. Diagonal restrictions count how many coordinates occur. A signed average detects which of them can be separated into distinct scalar factors.

\subsection{The coefficient of a diagonal}
For countable groups $P_h$ set
\[
 P=\prod_{h=1}^rP_h,\qquad
 W=\prod_{h=1}^r(P_h^m\rtimes S_m),\qquad m=n.
\]
Let $\Delta_i:P\to W$ repeat the $h$th entry in the first $i_h$ positions of its factor, using identities elsewhere. Put $t_h=i_h/m$, $0\le i_h\le m$. Extract the coefficient of $t_1\cdots t_r$ by interpolation on this grid. With $l_j$ the cardinal polynomials on $0,1/m,\ldots,1$, this cochain map is
\[
 \mathcal D=\sum_i\left(\prod_h l'_{i_h}(0)\right)\Delta_i^* .
\]

\begin{lemma}\label{extract}
$\mathcal D$ annihilates $J_{r+1}^n(W)$. On a product of $s+1$ positive-degree scalar classes it gives a finite sum of products pulled back from the parts of partitions of $\{1,\ldots,r\}$ into $s+1$ nonempty sets, one factor per part.
\end{lemma}
\begin{proof}
Restrict to $\prod P_h^m$. For each position $u$ let $e_u$ pull back by deletion of that coordinate, replacing it by the identity. The commuting projections
\[
 \prod_{u\in A}(1-e_u)\prod_{u\notin A}e_u
\]
sum over all subsets $A$ to the identity. In degree $p$, terms with $|A|>p$ vanish in cohomology. Indeed under Alexander--Whitney some active position must have degree zero in every multidegree. Its bar has one vertex, so $1-e_u$ kills the term. Naturality and the shuffle homotopy give a bounded primitive. The same proof in one block preserves closedness in all other blocks.

Average the permutation conjugations in $W$ independently in each block before restricting. Each is homotopic to the identity by the bounded prism between right translation and the identity on homogeneous tuples, commuting with the other block differentials. Hence this changes the concatenation by one bounded coboundary. For an active set with $a_h$ positions in group $h$, a position outside the first $i_h$ kills the restriction. Inside, symmetry makes the values equal for fixed counts. Thus the dependence on the grid is a sum of terms with factors
\[
 \prod_h\binom{i_h}{a_h}
\]
and coefficients pulled back from the coordinates with $a_h>0$. Empty support in positive degree factors through the trivial group. Explicitly a constant in that block is zero if closed in odd degree, and the coboundary of the same constant in the preceding degree if even.

For several blocks the counts multiply even when active sets overlap, because the permutations were averaged separately. Each surviving block contributes minimum degree one and maximum degree its cochain degree. Total degree at most $n$ makes interpolation exact. With $r+1$ blocks the requested coefficient vanishes. For scalar factors the square-free monomial distributes its variables among the factors without repetitions, giving precisely the claimed partitions.
\end{proof}

\subsection{Separating partitions}
Fix consecutive nonempty intervals $\mathcal C=(C_1,\ldots,C_s)$ partitioning $[r]=\{1,\ldots,r\}$. For each $j\ge1$ choose signs $H_{j,C}$ on $[j]^C$, identically one for singletons, so that for every nontrivial cut $C=A\sqcup B$,
\begin{equation}\label{cut}
 j^{-|C|}\left|\sum_v H_{j,C}(v)u(v_A)w(v_B)\right|
 \le K_r j^{-1/2}\|u\|_\infty\|w\|_\infty .
\end{equation}
Indeed maximize separately over the vertices of the two unit cubes. For independent random signs the probability of failure for each test is at most $2\exp(-K_r^2j^{|C|-1}/2)$ by the exponential moment bound $\cosh x\le e^{x^2/2}$. There are at most $2^{|C|}2^{2j^{|C|-1}}$ tests, so a fixed large $K_r$ suffices. Put $H_j(v)=\prod_C H_{j,C}(v_C)$. Any partition into more than $s$ parts splits some $C$. Fixing the variables outside $C$ and grouping the parts into two sides gives \eqref{cut} for the average against a product over this partition. On the other hand the average of $H_j^2$ is one.

\subsection{Lifting contractions}
Two facts about Theorem~\ref{retract} will be useful. First, $R_W$ preserves both filtrations. For $J_r$ restrict, then deflate in the prescribed order. The means on later blocks preserve the finite cocycle identities. Within the block considered the cochain identity is \cite[Theorem 3.1]{MZ}, with previous arguments fixed. The remaining means preserve zero.

Second, lift the entries of countable families separately by Lemma~\ref{families}. For any bounded array of coefficients, contract one entry from each family by summing the weighted products. The sums of absolute values are bounded by the coefficient bound times the product of the family bounds. After restriction to the free group each lifted family differs from its inflation by coboundaries with bounded family of primitives, by the proof of Lemma~\ref{families} and the alternation prism. Replace one family at a time. Leibniz gives a bounded primitive by inserting the corresponding primitive in that slot with the preceding degree sign. Thus the restriction is cohomologous to inflation of the original contraction. In particular for coefficient norm at most one the cost of the replacement in slot $h$ is at most $L(b_h)\prod_{a\ne h}L(c_a)$, where $b_h$ is its family of primitives and $c_a$ are the other families at that step. Applying deflation only now recovers the original class. This argument requires no continuity of deflation on pointwise limits.

\begin{proof}[Proof of Theorem~\ref{lengths}]
By inflation and final deflation we can assume $\Gamma$ free of countable rank. Take an alternating representative $f$ in degree $d$, using the canonical choice of Lemma~\ref{normal} if $d=2$. Fix the group $\Sigma$ of a closed oriented hyperbolic surface of genus two, a finite fundamental bar cycle $z$ and the alternating normalized area cocycle $\eta$ with $\eta(z)=1$.

Take $P_h$ to be the free product of copies labelled $(j,t)$, $1\le t\le j$, of $\Gamma$ for $h=1$ and $\Sigma$ otherwise. Extend $f$ or $\eta$ separately from each copy by the free product projection in Section~\ref{geometry}. The median bound controls the sum of absolute values across all labels. In the $h$th wreath factor of $W$ average the $m$ coordinate pullbacks. On homogeneous vertices $(u,\sigma)$ take $u_l$ at the same position $l$ throughout the tuple before averaging in $l$. Left translation permutes the positions and left translates their entries, giving invariance. Restriction along $\Delta_i$ multiplies the original cocycle by $t_h$, since constant tuples contribute zero. Lift each entry to $G$ and write $u_{h,j,t}$ for the result.

In increasing order form
\[
 B_C=\sum_{j\ge1}\sum_{v\in[j]^C}H_{j,C}(v)
          \left(\smile_{h\in C}u_{h,j,v_h}\right),
 \qquad L[f]=[B_{C_1}\smile\cdots\smile B_{C_s}].
\]
The synchronized sum is a bounded contraction separately closed in the elementary blocks. For $d\ge3$ a change by a bounded coboundary admits alternating primitives of degree at least two, so the median bound and Lemma~\ref{families} apply also to the difference. For $d=2$ the choice is linear on classes. Infimizing over representatives gives the seminorm bound.

Let $\iota_{j,v}:\Gamma\times\Sigma^{r-1}\to P$ include the copies $(j,v_h)$. For cochains $c$ on $P$ put
\[
 (A_jc)(\tau)=j^{-r}\sum_{v\in[j]^r}H_j(v)
 c\big((\iota_{j,v})_*(\tau\times z^{\times(r-1)})\big).
\]
Here and below $\times$ is the signed shuffle. These maps commute with the differential since $z$ is a cycle. Their norms are bounded independently of $j$ by the shuffle count times $\|z\|_1^{r-1}$ in each degree. Take a pointwise ultralimit $A$ along a free ultrafilter. A single global coboundary goes to the coboundary of the pointwise ultralimit of its transformed primitives.

Put $T=A\mathcal D R_W$. On the constructed product, recovery on $W$ gives the original contractions. The diagonals supply $t_1\cdots t_r$ and restriction leaves only the designated labels. Each step from the wrong factor in a shuffle gives a repeated projected vertex. The unique surviving shuffle is in block order with positive sign. Evaluation gives $H_j(v) f(\tau)\eta(z)^{r-1}$, so the second sign yields $TL=1$.

Lemma~\ref{extract} eliminates $J_{r+1}^n$. For $D_{s+1}^n$ choose its decomposition after extraction on $P$ before applying any $\iota_{j,v}$. The error is a single bounded coboundary. Expanding the fixed finite cycles and shuffles gives products on disjoint parts of a partition, killed in the limit by \eqref{cut}. This proves the claim before reduction. Boundedness gives the assertion about the closed denominator.
\end{proof}

At $n=2r$ one still obtains a complemented $\ell^\infty$ by using for $\Gamma$ a countable free product of surface groups, weighting the area extensions by a bounded sequence and testing on the individual fundamental cycles. The algebraic conclusion also retains classes of seminorm zero, for instance those of \cite[Theorem F]{UG} when $d\ge3$.

The same scalar target accommodates $H_b^d(\Gamma;\ell^\infty(\mathbb N))$ with trivial action. Attach an extra label $k$ to each copy, synchronize it within each interval and use the $k$th coordinate of $f$ in the first slot. Read the same $k$ in all copies for recovery. The estimates on representatives, primitives and ultralimits are uniform in $k$. On the free group in degree two choose ordinary primitives zero on the generators. Successive applications of the defect inequality, including on inverse letters, bound their values on each fixed word uniformly in $k$. Homogenization changes them by a uniformly bounded family. Inflation and deflation act coordinatewise with the same bounds, giving the assertion directly on vector-valued cochains.

Appendix~\ref{cost} gives a sharper bound on the norm of the
recovery map when $s=r=1$.

\section{Invisible classes and duality}\label{invisible}

Put
\[
 X=\ell^\infty(\mathbb N;\ell^\infty(\mathbb N))/
       c_0(\mathbb N;\ell^\infty(\mathbb N)).
\]
Truncating rows shows that the norm is $\limsup_j\sup_k |a_{jk}|$. We use the entire row because a limit along a fixed column can miss a matrix supported on the diagonal.

\subsection{Detecting reduced classes}
For a Banach chain complex and $f\in C_d^*$ let
\[
 q_j(f)=\sup_{\|x\|\le1,\ \|\partial x\|\le1/j}|f(x)|
       =\inf_b\big(\|f-\delta b\|+\|b\|/j\big).
\]
Indeed extend the functional on the graph $x\mapsto(x,j\partial x)$ with the maximum norm by Hahn--Banach and use the sum norm on its dual. Thus $q_j$ decreases to distance from the coboundaries, by first fixing $b$ and then taking the infimum. For separable chain spaces one can take dense sequences in the test sets, obtaining an isometric embedding of reduced dual cohomology into $X$ by evaluation. To construct invisible classes we let the coboundary vary with the
test chain. A fixed coboundary would give evaluations tending to zero.

\begin{lemma}\label{quasi}
In every degree $d\ge3$ there is a countable group $P_d$ with alternating bounded coboundaries $f_j=\delta b_j$ of norm at most one and finite bar chains $\psi_j$ of mass at most one such that
\[
 \|\partial\psi_j\|_1\longrightarrow0,\qquad f_j(\psi_j)\ge c_d>0.
\]
\end{lemma}
\begin{proof}
We use the cyclic cover of \cite[Proposition 21.2]{UG}, adapting
Soma's construction \cite[pp.~588--591]{Soma}. Choose a closed oriented hyperbolic $d$-manifold with positive first Betti number by \cite{Millson}. Represent a primitive integral one-class by a smooth map to the circle with regular value zero. On the associated infinite cyclic cover $Y$ the lifted height $h$ is proper and satisfies $h(Tx)=h(x)+1$ for a deck generator $T$. The oriented level at zero projects to the Poincaré dual of the class. Choose a closed form $\eta$ pulled back from the base integrating to one on the level. Let $z$ represent that level and choose a finite chain $w$ with $\partial w=Tz-z$ using the compact band between consecutive levels. Then
\[
 w_j=j^{-1}\sum_{k=0}^{j-1}T^kw
\]
has bounded mass and boundary mass at most $2\|z\|_1/j$.

Choose $A$ bounding absolute heights on the straightening of $z$. Take a smooth bounded function $u_j$ equal to the identity on $[-A,j+A]$ with $|u'_j|\le1$ by integrating a cutoff. On tuples in hyperbolic space integrate $u_j(h)\eta$ on straight simplices, using normalized hyperboloid interpolation. This gives invariant alternating bounded cochains for each $j$ since $d-1\ge2$ and straight simplex volumes are bounded \cite{Haag}. Their coboundaries integrate $u'_j(h)dh\wedge\eta$ and are uniformly bounded. On the vertex tuples of $w_j$ their coboundaries evaluate to one by Stokes, since the two straightened ends differ in height by $j$ and $\eta$ is deck invariant.

Project the vertices equivariantly to one orbit of $P_d=\pi_1Y$. The prism changes the evaluations by at most a constant times $\|\partial w_j\|_1$, using the uniform cocycle bound. The projected boundaries still have mass at most $2\|z\|_1/j$. Let $M,F\ge1$ bound the masses of the projected chains and
the norms of the coboundaries, respectively. Restrict the cochains to this orbit. Divide the projected
chains by $M$ and the coboundaries and their primitives by $F$.
The resulting evaluations tend to $1/(MF)$. Discarding finitely
many terms gives the claim with $c_d=1/(2MF)$.
\end{proof}

\begin{theorem}\label{rows}
For $1\le s\le r$ and $n\ge2r+1$ there are bounded maps
\[
 X\xrightarrow{S}\overline H_b^n(G)\xrightarrow{U}X,\qquad
 US=1,\qquad U(\overline{B_{s,r}^n})=0.
\]
The image of $S$ lies in $I^n(G)$ and is represented in $D_s^n\cap J_r^n$.
\end{theorem}
\begin{proof}
We repeat the construction of Theorem~\ref{lengths} on cochains.
Each row separately represents zero. The point is to sum the rows
before passing to cohomology, since the primitives need not be
uniformly bounded across rows.

Use copies labelled $(j,k,t)$ for $k\ge1$, $1\le t\le j$. In the first position use $P_d$ of Lemma~\ref{quasi} with $d=n-2r+2$ and $f_j$ on each corresponding copy. Keep the surface factors elsewhere. For each interval use
\[
 B_C(a)=\sum_{j,k}\sum_{v\in[j]^C}
 H_{j,C}(v)a_{jk}^{(C)}
 \left(\smile_{h\in C}u_{h,j,k,v_h}\right)
\]
where $a_{jk}^{(C)}=a_{jk}$ if $1\in C$ and one otherwise. As before the contractions are bounded. For fixed $j$ the primitives $b_j$ have the same norm in every copy and degree at least two. The median argument and Lemma~\ref{families} control the sum of their absolute values over all $k,t$ within the row. Hence truncating the coefficient matrix to finitely many rows gives a bounded coboundary. The products converge pointwise with a common bound as the truncation grows, so evaluation on every summable cycle gives zero. For row norms tending to zero convergence is uniform, giving $S$ on $X$ after reduction.

Apply $\mathcal D R_W$, using its cochain formulas, then read the copies $(j,k,v_h)$ in the signed average $A_j$ evaluated at $\tau=\psi_j$. Divide by $f_j(\psi_j)$ and take the resulting matrix modulo vanishing rows. For a coboundary $\delta b$ the entries are bounded by $C_{n,r}\|b\|\|\partial\psi_j\|_1$ uniformly in $k$. This defines a bounded map $U$ on reduced classes. The surviving shuffle gives $a_{jk}$ exactly for the recovered contraction. Changing the representative gives a vanishing row error. Lemma~\ref{extract} eliminates $J_{r+1}^n$, and for $D_{s+1}^n$ estimate \eqref{cut} gives $O(j^{-1/2})$ uniformly in $k$ since the masses of $\psi_j$ are bounded. The one coboundary from the decomposition contributes a further $O(\|\partial\psi_j\|_1)$. Continuity gives the closed denominator.
\end{proof}

One can require $l$ invisible factors for $1\le l\le\min(s,n-2r)$. Assign degree three to the first position in each of the first $l$ intervals and degree two elsewhere, adding the remaining $n-2r-l$ to the first position. Use Lemma~\ref{quasi} at the selected positions. Each corresponding interval is invisible by row truncation even with constant coefficients one. Divide by the product of the $l$ evaluations, at least $c_{3+n-2r-l}c_3^{l-1}$. The boundary of the shuffle has norm bounded by a constant times the sum of the boundary norms. Thus for $s=r$ and $n\ge3r$ the constructed classes are products of $r$ invisible classes.

\begin{proof}[Proof of Theorem~\ref{dual}]
Use Theorem~\ref{rows} with $s=r=1$. The row-constant matrices give a complemented $E=\ell^\infty/c_0$ in $X$ by reading the first column. The projection $SU$ restricts to every closed subspace containing its image and descends through the stated denominator.

Put $\mathfrak c=2^{\aleph_0}$. Infinite branches of the binary tree give $\mathfrak c$ infinite subsets of a countable set with pairwise finite intersections, by taking their prefixes. Their indicators in $E$ span an isometric copy $u:c_0(\mathfrak c)\to E$ after closure, since finitely many intersections do not affect the quotient norm. If $i:E\to Y^*$ had a bounded left inverse $p$, the map
\[
 p J_Y^*(iu)^{**}:\ell^\infty(\mathfrak c)\longrightarrow E
\]
would extend $u$, where $J_Y$ is the canonical embedding. Its values on all coordinate vectors have norm one. By \cite[Theorem 1.1]{Drew} it is an isomorphism onto its image on the bounded functions supported on some subset of cardinality $\mathfrak c$. This contradicts $2^{\mathfrak c}>\mathfrak c=|E|$. Complementability is transitive.
\end{proof}

\subsection{Powers of invisible classes}
\begin{corollary}\label{powers}
For every even $d\ge4$, the classes $x\in I^d(G)$ satisfying
\[
 x^r\notin\operatorname{cl}\bigl(J_{r+1}^{rd}(G)\bigr)
 \quad\text{for every }r\ge1
\]
form a dense $G_\delta$ in $I^d(G)$ for the norm topology. Here $\operatorname{cl}$ denotes norm closure.
\end{corollary}
\begin{proof}
Fix $r$ and choose an alternating cocycle $f$ representing a nonzero
class in $I^d(F_2)$ by Theorem~\ref{dual}. Use the groups $P,W$ of
Section~\ref{filtration} with $P_h=F_2$ and $m=rd$. Let $u$ on $W$
be the sum over the $r$ factors of the coordinate averages of $f$.
Each average is invisible, since averaging the projected tuples
defines a contractive chain map on summable chains modulo translations.
Indeed, left translation permutes the positions and translates each
projected tuple as a whole.
Thus $v=J_W[u]$ is invisible by Proposition~\ref{preserve}.

Write $f_h$ for the pullback of $f$ from the $h$th factor of $P$.
On a partial diagonal $u$ restricts to $\sum_h t_h f_h$.
Since $R_W$ is multiplicative and $d$ is even, the coefficient
of $t_1\cdots t_r$ gives
\[
 \mathcal D R_W(v^r)=r!\,[f_1\smile\cdots\smile f_r].
\]
The right hand side survives reduction. Indeed the formula for
$q_j$ gives chains $\tau_j$ of mass at most one with
$\|\partial\tau_j\|_1\le 1/j$ and $f(\tau_j)\ge\|[f]\|/2$.
By the shuffle formula the chains $\tau_j^{\times r}$ have mass at
most $N=(rd)!/(d!)^r$ and boundary mass at most $rN/j$. Only the shuffle in block order contributes,
giving $f(\tau_j)^r$. Every coboundary tends to zero on these chains,
and the uniform mass bound extends this to norm limits of coboundaries.
Since $R_W$ preserves the filtrations, Lemma~\ref{extract} and
continuity show that $\mathcal D R_W$ kills
$\operatorname{cl}\bigl(J_{r+1}^{rd}(G)\bigr)$. Thus $v^r$ lies outside that subspace.

The choice of $v$ may depend on $r$. For fixed $r$ the condition is open by continuity of multiplication.
To see density, take any $x\in I^d(G)$. Modulo the same closed
subspace the polynomial $(x+tv)^r$ has nonzero leading coefficient
and hence at most $r$ real zeros. Apply Baire's theorem to the
closed subspace $I^d(G)$ of reduced bounded cohomology.
\end{proof}

\section{A free module of invisible classes}\label{module-section}

Invisibility is preserved by multiplication by bounded classes, by capping a summable cycle with a bounded cocycle. We give one simultaneous construction for all monomials. Let $V_e=\ell^\infty(\mathbb N)$ in degree $e\ge2$ and let $\mathcal F$ be the free graded-commutative algebra on $\bigoplus_{e\ge2}V_e$. Let $X_d$ denote $X$ in degree $d\ge3$.

\begin{theorem}\label{module}
There are a unital graded embedding $\theta:\mathcal F\to\overline H_b^*(G)$ and bounded linear maps $v_d:X_d\to I^d(G)$ such that
\[
 \mathcal F\otimes\bigoplus_{d\ge3}X_d\longrightarrow I^*(G),
 \qquad a\otimes x\longmapsto\theta(a)\smile v_d(x)
\]
is injective. For monomials of length $l$ the map remains injective modulo $\overline{J_{l+2}}$ in each total degree. All tensor products here are algebraic.
\end{theorem}
\begin{proof}
For each $e\ge2$ take a closed oriented hyperbolic $e$-manifold with group $\Pi_e$, fundamental bar cycle $z_e$ and normalized bounded volume cocycle $\eta_e$. For $d\ge3$ take a free product $B_d$ of copies of $P_d$ labelled $(j,k)$, with the separate median extensions $f_{d,j,k}$ of $f_j$ and corresponding tests $\psi_{d,j,k}$ from Lemma~\ref{quasi}.

For each finite list $\lambda=((e_1,i_1),\ldots,(e_l,i_l))$, with $e_a\ge2$ and $i_a\in\mathbb N$, allowing repetitions and the empty list, form the product
\[
 B_d\times\prod_{a=1}^l\Pi_{e_a}.
\]
Replace each factor by its wreath product with $S_m$ as in Section~\ref{filtration}, with $m=d+\sum e_a$, obtaining $W_{d,\lambda}$. Let $W$ be the countable free product of all these groups. Write $M_a$ for coordinate averaging in slot $a$, starting at zero. On each block set
\[
 u_e(w)=\frac{1}{\max(1,l)}\sum_{a:e_a=e}w(i_a)M_a\eta_e .
\]
The norm is at most $\|w\|_\infty\|\eta_e\|$. For the module in degree $d$ use the entries $M_0 f_{d,j,k}$ on blocks starting with $d$ and zero elsewhere. The family bound is uniform across blocks, as is the bound for primitives within each fixed row.

Extend to $W$ by the median construction and lift to $G$. The classes of $u_e(w)$ define $\theta$ by graded commutativity. For $v_d(x)$ choose any matrix representing $x$, lift each entry separately and sum with its coefficients as in Theorem~\ref{rows}. This gives bounded maps into the invisible ideal. Recovery by $R_W$ gives the original classes by Lemma~\ref{families}.

Restrict after recovery to $W_{d,\lambda}$ and extract $[t_0\cdots t_l]$. Evaluate on
\[
 \psi_{d,j,k}\times z_{e_1}\times\cdots\times z_{e_l},
\]
divide by $f_j(\psi_j)$ in degree $d$, multiply by $\max(1,l)^l$ and pass to $X$. For each fixed list this bounded operator kills $\overline{J_{l+2}}$ by Lemma~\ref{extract} and the vanishing boundary estimate. Other starting degrees vanish on restriction, shorter monomials miss a variable, and longer ones already lie in the denominator. On $w_1\cdots w_l\otimes x$ with $w_b\in V_{p_b}$ the surviving shuffles give
\[
 (-1)^{d\sum_b p_b}
 \sum_{\pi:\,p_b=e_{\pi(b)}}\epsilon(\pi;p)
 \left(\prod_b w_b(i_{\pi(b)})\right)x ,
\]
where the sum is over bijections and $\epsilon$ counts inversions between odd degrees by a minus sign each. The initial sign moves the invisible class to the front. Reordering in cohomology is legitimate since coboundaries give vanishing rows.

On the finite-dimensional spans occurring in a given tensor, coordinate evaluations span the dual. Their products therefore separate tensors. Graded symmetrization followed by the quotient to the graded-commutative algebra is multiplication by $l!$, also with coefficients in $X_d$. Varying the lists proves both injectivity assertions. Taking any fixed nonzero $x$ proves injectivity of $\theta$.
\end{proof}

In particular each degree $e\ge2$ supplies continuum many free generators, as witnessed by the independent vectors $(t^i)_{i\ge1}$ for $0<t<1$. Length $l$ in the algebra itself survives modulo $\overline{J_{l+1}}$ by multiplying a putative relation by $v_d(x)$ for $x\ne0$. For fixed nonzero homogeneous $a$ of length $l$ some list reads a nonzero scalar multiple of $x$ on $\theta(a)\smile v_d(x)$. Dividing that test by the scalar gives a complemented copy of $X_d$ even modulo $\overline{J_{l+2}}$.

\appendix
\section{The cost of one coefficient}\label{cost}
For $r=s=1$ one may dispense with the auxiliary free product. Take $W=\Gamma^m\rtimes S_m$ for arbitrarily large $m$. Coordinate averaging in positive degree is contractive and its restriction along the $i$th partial diagonal is
$(i/m)\operatorname{id}$ on cohomology. Indeed, on alternating
representatives the inactive positions contribute zero. In fact the degree bound in Lemma~\ref{extract} improves to $h=\lfloor n/2\rfloor$. On the normalized bar the degree-one boundary problem has a bounded solution
\[
 s[g]=\sum_{k\ge0}2^{-k-1}[g^{2^k}\mid g^{2^k}].
\]
The boundary telescopes to $[g]$. Set $s$ zero in other degrees. The map $1-\partial s-s\partial$ kills degree one. Under Alexander--Whitney each active position belongs to the strictly positive part of its normalized complex. Apply this homotopy in each such factor in turn with the total-complex signs. All maps are bounded for the projective chain norm for fixed $m,n$. The tensor in degree $n$ vanishes if $2|A|>n$. Normalizing separately in each block gives the same improvement there.

Put $c=\cos(\pi/(2h))$ and $x_j=(c-\cos(j\pi/h))/(1+c)$ for $1\le j\le h$. For interpolation at $0,x_1,\ldots,x_h$ the derivative weights at positive nodes have signs $(-1)^{j-1}$ by the cardinal product formula. The polynomial $-T_h(c-(1+c)t)$, where $T_h(\cos u)=\cos(hu)$, vanishes at zero and takes precisely these signs. Thus the sum of absolute weights at positive nodes is its derivative $h\cot(\pi/(4h))$. Its norm on $[0,1]$ is one, proving optimality among exact differentiation formulas for degree at most $h$ with zero constant term on this interval. Approximate the nodes by distinct grid points and recompute the weights. By continuity the recovery norm is at most $h\cot(\pi/(4h))+\epsilon$ for large $m$, since the zero node acts trivially. This bound concerns recovery alone.

\end{document}